\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[textwidth=6.08in,textheight=8.95in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\newcommand{\C}{\mathbb C}
\newcommand{\K}{\mathcal K}
\newcommand{\Z}{\mathcal Z}
\newcommand{\B}{\mathcal B}
\newcommand{\ext}{\mathcal C}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\ns}{\mathbin{\oplus}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\title{\Large\bfseries Differential transcendence after factorial division\\[4pt]
\large Countable singular sets, exact ranks and independent dilates}
\author{Jouni Helminen\\[2pt]\small Independent Researcher}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Suppose an analytic germ continues single-valuedly off a countable
compact subset of the sphere. If infinitely many singularities
are genuine, dividing its Taylor coefficients by factorials gives
a differentially transcendental function, even over the field
generated by factorial transforms of single-valued germs with finitely
many singularities on the sphere. We compute
the Cantor--Bendixson rank after every polynomial operation on its
derivatives. The proof descends through arbitrary countable ordinals
by turning a hypothetical relation into a linear equation for a
local contribution of smaller rank. Two such functions become differentially
independent after rescaling one argument outside a countable set.
We give an example with infinitely many exceptional scales and
determine all differential relations among its dilates.

\end{abstract}

\section{What can cancel?}
Write $D=d/dz$. For a germ $f(q)=\sum a_n q^n$ analytic at zero,
factorial division gives the entire function
\[
 H(z)=\B f(z)=\sum_{n\ge0}a_n z^n/n!.
\]
The inverse operation takes products to binomial convolution.
For instance the ordinary series associated to $(\B f)(\B g)$
has coefficients $\sum_{j=0}^n\binom nj a_j b_{n-j}$ if $g$ has
coefficients $b_j$. There can be substantial cancellation in this
sum. We ask whether that cancellation can reduce the number of
successive accumulations of singularities.

For a closed set delete all isolated points at each successor
stage and intersect at limit stages. We use the \emph{last nonempty}
stage as rank for a nonempty countable compact set. Thus a nonempty
finite set has rank zero. The sets lie on the Riemann sphere, so
an infinite discrete family escaping to infinity contributes an
accumulation at infinity. We assume single-valued holomorphic
continuation off a countable compact exceptional set. The precise
set we rank is the smallest carrier of
\[
 \ext H(s)=\sum_{n\ge0}D^nH(0)s^{-n-1}=f(1/s)/s.
\]
Inversion transfers every positive rank to the ordinary side.
The factor $1/s$ can change the status of an isolated point at zero
but cannot change a positive top rank.

Write $h(H)$ for this rank for $H\ne0$. In Cantor normal form
an ordinal has finitely many nonzero integer coefficients at
powers $\omega^\beta$. The natural sum $\alpha\ns\gamma$ adds
these coefficients without discarding lower powers. For example
$1\ns\omega=\omega+1$ and $(\omega+2)\ns(\omega+3)=\omega\cdot2+5$.
It is commutative, associative and strictly increasing in each
argument by lexicographic comparison.

Call a function differentially algebraic (DA) over a differential
field if some nonzero polynomial over that field vanishes on a finite
list of its derivatives, starting with the function itself.
Let $R$ be the ring of transforms with finite carriers, including
zero, and $\K=\Frac(R)$. Write $d\odot\alpha$ for the natural sum
of $d$ copies of $\alpha$, with $0\odot\alpha=0$.

\begin{theorem}[Rank after differentiation and multiplication]\label{main}
Suppose $h(H)=\alpha>0$. For every nonzero polynomial $P$ over
$R$ in finitely many jet variables, of total degree $d$,
\[
 P(H,DH,\ldots,D^rH)\ne0,\qquad
 h\big(P(H,DH,\ldots,D^rH)\big)=d\odot\alpha .
\]
In particular $H$ is differentially transcendental over $\K$.
\end{theorem}

\begin{theorem}[Changes of scale]\label{scale}
If $H,J$ have countable carriers of positive rank, then $H(z)$
and $J(cz)$ are differentially independent over $\K$ for all
but countably many $c\in\C^\times$. The exceptional set can
be countably infinite. Moreover every such $H$ has a continuum
of dilates that are jointly differentially independent over $\K$.
\end{theorem}

Differential independence means algebraic independence of all
derivatives, including order zero. The proof gives a countable
set of candidate exceptions directly from the two carriers.
Section~\ref{family} gives an example in which every candidate
occurs and determines every relation among all the dilates.

For example, $H D^2H-(DH)^2$ cancels the square of every pure
exponential in a sum of exponentials. Nevertheless its rank is
exactly $\alpha\ns\alpha$ whenever the original carrier is infinite.

The question of Pak and Yeliussizov \cite[Problem~2.4]{pak}
concerns simultaneous differential algebraicity of ordinary and
exponential generating functions (see also the companion paper
\cite{borel2026} for meromorphic functions, partitions, and
quasimodular forms). In our continuation class,
differential algebraicity of the exponential series alone forces
the ordinary series to have at most finitely many singularities.
This leaves the finite case, multivalued continuation, natural
boundaries and divergent ordinary series outside that conclusion.

\begin{theorem}[Product law]\label{product}
For nonzero transforms with countable compact carriers,
\[
                   h(HJ)=h(H)\ns h(J).
\]
\end{theorem}
For a concrete application let $f_0(q)=q$ and $f_{m+1}=\tan(f_m)$.
All $f_m$ are DA, yet $h(\B f_m)=m$ for $m\ge1$ as we show
in Section~\ref{examples}. Thus even among DA inputs the theorem
distinguishes indefinitely many levels of accumulation.

The upper bound follows by a compactness argument. The lower
bound has to survive coincidences of sums, arbitrary principal
parts and arbitrarily many levels of accumulation. Our proof uses
a minimal annihilator. The crucial choice is to minimize over
elements killed by \emph{any power} of a fixed factor.

\paragraph{How the proofs fit together.}
Suppose a relation erases the whole predicted rank. Look at a
point just below the last surviving set. A product can reach
that point at the required rank only by moving one factor away
from its top point. Summing over the possible factors gives
the familiar product rule. We use it twice. First it excludes
zero divisors in the algebra of leading contributions. Then
it turns a nonlinear differential relation into a linear equation
for a contribution of lower rank.

For a family the difficulty is deciding \emph{which} function
moves. Two functions may have identical rank, yet the small
displacements from their accumulation points may be disjoint.
Changing the scale changes those displacements. This is why
the same argument that controls cancellations in a product also
detects independent dilates.

\paragraph{A related product law.}
L'Innocente and Mantova \cite[Proposition~3.4.3]{LM} prove a
natural-sum degree law for generalized power series with
nonpositive real exponents over a field of characteristic zero.
Their degree comes from the order type of a well-ordered support.
Here the carrier can lie anywhere in the complex plane, and the
local contributions can have essential singularities. Even on the
real line the set $\{0\}\cup\{1/n:n\ge1\}\cup\{-1/n:n\ge1\}$
is well ordered in neither direction. We instead use the topology
of the carrier and the action of differentiation on each piece.

\section{Local contributions at a countable ordinal}
We recall the analytic construction from \cite{relations} in detail
to specify exactly what changes at arbitrary ranks.
An entire function of exponential type has a convergent exterior
series near infinity, by Cauchy estimates and Stirling's formula.
For large positively oriented circles one has
\[
 H(z)=\frac1{2\pi i}\oint e^{sz}\ext H(s)\,ds,\quad
 \ext(e^{az}H)(s)=\ext H(s-a),\quad
 \ext(DH)=s\ext H-H(0).
\]
These identities follow by coefficient comparison. Call a compact
countable $C\subset\C$ a carrier if $\ext H$ extends single-valuedly
and holomorphically off $C$, including at infinity.
The complement of a countable compact set is path connected:
join two points through a point off countably many forbidden lines.
Two continuations therefore agree off the union of their carriers.
The local extensions across removable points agree on overlaps
by density of the common domain. Removing all such points gives
a closed carrier $C_H$ contained in any other carrier, since the
other continuation supplies the required extension wherever it
is regular. This also covers an initially nonclosed countable
exceptional list if one has compatible holomorphic germs at every
point outside it. The union of their domains is open and its
complement is closed and countable.
An empty carrier forces $H=0$ by Liouville's theorem.

\paragraph{Local calculus.}
Every point of a countable compact plane set has arbitrarily small
clopen neighbourhoods in that set. Choose circle radii missing the
countable set of distances. For a clopen part $A$ of a carrier $C$,
choose a polygonal neighbourhood $U$ of $A$ with closure disjoint
from $C\setminus A$. Integrate over all oriented boundary components.
Writing $H_A$ for the contribution to the circle formula, we have
\[
 H=H_A+H_{C\setminus A},\qquad
 \ext H_A(s)=\frac1{2\pi i}\int_{\partial U}
                   \frac{\ext H(u)}{s-u}\,du\quad(s\notin\overline U).
\]
Indeed the splitting follows by contour deformation and the second
formula holds first near infinity by expansion. Shrinking $U$
continues the right side off $A$. In particular $C_{H_A}\subseteq A$.
The complementary contribution is regular there, so
\begin{equation}\label{piece}
                         C_{H_A}=C_H\cap A.
\end{equation}

Sums are carried by unions and $D$ preserves any upper carrier.
If $C,L$ carry $H,J$, respectively, then $C+L$ carries $HJ$.
For $s\notin C+L$ take polygonal neighbourhoods $U,V$ of the two
sets with $s\notin\overline U+\overline V$. The formula
\[
 \frac1{(2\pi i)^2}\int_{\partial U}\int_{\partial V}
      \frac{\ext H(u)\ext J(v)}{s-u-v}\,dv\,du
\]
gives $\ext(HJ)$ near infinity by the circle formula. At any
admissible $s$ two choices give the same value by shrinking both
to common smaller neighbourhoods, one variable at a time. Thus
the local formulas glue to a single holomorphic function.

Put $\Z=\{U\text{ entire}: |U(z)|=O_\epsilon(e^{\epsilon|z|})
\text{ for every }\epsilon>0\}$, $F=\Frac(\Z)$, and
$\K=F(e^{az}:a\in\C)$. All are closed under differentiation.
The functions carried by $\{0\}$ are exactly $\Z$, by the circle
formula and Cauchy estimates. A local contribution at an isolated
point $a$ is $e^{az}U$, $U\in\Z$, nonzero at a genuine singularity.
In particular exponentials at distinct rates are independent over
$F$, by clearing denominators and separating the points. The finite
decomposition gives $R=\sum_{a\in\C} e^{az}\Z$ (finite sums)
and thus the stated description of $\K$.

\paragraph{Ranks.}
The derived sets of a countable compact metric space become empty
at a countable stage. Otherwise the decreasing closed sets must
stabilize before the first uncountable ordinal, since a countable
base can witness only countably many strict decreases. A nonempty
stable set contradicts density of isolated points. Compactness
rules out a first empty set at a limit. The last set is finite.
Write $\rk_C(u)$ for the last stage containing $u$. All sufficiently
nearby other points have strictly smaller rank.

Write $C^{(\xi)}$ for the set at stage $\xi$, starting with $C$.
Isolated points are dense in each nonempty derived set by Baire's
theorem, since each relatively open subset is locally compact and
countable. Consequently, if $\xi<\rk_C(u)$, every neighbourhood
of $u$ contains infinitely many points of \emph{exactly} rank $\xi$.
Indeed $u$ is non-isolated in $C^{(\xi)}$, whose isolated points
have precisely that rank.

\begin{lemma}[Rank before analytic cancellation]\label{sumset}
For countable compact $C,L$ and $p\in C+L$,
\begin{equation}\label{upper}
 \rk_{C+L}(p)=
 \max_{\substack{u\in C,\,v\in L\\u+v=p}}
           \big(\rk_C(u)\ns\rk_L(v)\big).
\end{equation}
The analogous formula holds for any finite number of summands.
For a finite union the point rank is the largest rank among the
sets containing the point.
\end{lemma}
\begin{proof}
On a convergent sequence each point rank is eventually at most
the rank of the limit, strictly less for points different from
the limit. Thus a sequence of pairs over $p$ whose rank sums
increase to the supremum has a subsequence converging to a maximizer.
For the upper bound induct on the stage attained by $p$. At a
successor take distinct sums approaching $p$ and pass to a
convergent subsequence of witnessing pairs for the preceding stage.
At least one coordinate differs from its limit in each pair, so
the limiting rank sum strictly increases. At a limit the fixed
maximum dominates every preceding stage.

Conversely fix a pair and induct on its rank sum $\tau$. The
claim at zero is immediate. Choose the smallest power
$\lambda=\omega^\beta$ occurring in $\tau$ and a coordinate,
say $u$, whose rank $\alpha$ contains that power. Delete one
copy of $\lambda$ to obtain $\alpha^-$ and $\tau^-$, respectively.
For every $\eta<\lambda$, move $u$ alone through points of rank
$\alpha^-+\eta$ tending to $u$. By induction the distinct sums
approaching $p$ have rank at least $\tau^-+\eta$. Thus $p$
survives through $\sup_{\eta<\lambda}(\tau^-+\eta+1)=\tau$.
Here $+$ on ordinals denotes ordinary ordinal addition.
Iteration gives the finite sum formula. Derived sets commute with
finite unions, by induction using nestedness at limits.
\end{proof}

\section{The algebra of local contributions}
Let $V_\alpha$ consist of zero and the functions of rank at most
$\alpha$ whose only possible point of rank $\alpha$ is the origin.
Let $V_{<\alpha}$ consist of zero and functions of strictly smaller
rank, with carriers allowed anywhere. Define
\[
 A_\alpha=V_\alpha/V_{<\alpha},\qquad
 A=\bigoplus_{\alpha<\omega_1}A_\alpha,\qquad A_0=\Z .
\]
By \eqref{upper} and strict increase of natural sum, multiplication
descends to $A_\alpha A_\gamma\subseteq A_{\alpha\ns\gamma}$.
In fact the only pair that could attain the target grade is
$(0,0)$, and changing either representative by a lower term
produces only lower terms. This makes $A$ a commutative complex
algebra with a grade-preserving derivation $\partial$ induced by $D$.

\paragraph{Symbols.}
If $p$ is missing or has rank at most $\rho$ in an upper carrier,
intersect the carrier with a small disk about $p$ whose boundary
misses the carrier and which contains
no other point of rank at least $\rho$. Translate the contribution
by multiplying by $e^{-pz}$ and take its class in $A_\rho$.
Write the result as $\sigma_{p,\rho}(H)$. Two such choices agree
after restriction to a smaller common disk in the union of the
carriers. Indeed the discarded compact parts have rank strictly
below $\rho$, and the smaller contour uses the same exterior function.
This also proves additivity by taking a common contour for a finite
sum. By \eqref{piece} the class is nonzero exactly when $p$ has
genuine rank $\rho$ in $C_H$. The derivative acts on this symbol
by $\partial+p$.

\begin{lemma}[Local product formula]\label{local}
Suppose every tuple $(u_i)$ in the chosen carriers $C_i$ summing
to $p$ has natural rank sum at most $\rho$. Then
\[
 \sigma_{p,\rho}\Big(\prod_i H_i\Big)=
 \sum_{\substack{\sum_i u_i=p\\\bigoplus_i\rk_{C_i}(u_i)=\rho}}
                 \prod_i \sigma_{u_i,\rk_{C_i}(u_i)}(H_i).
\]
\end{lemma}
\begin{proof}
Infinitely many distinct attaining tuples would accumulate at a
tuple over $p$ of strictly larger rank sum, by the same strict
increase used in Lemma~\ref{sumset}. In each carrier choose disjoint
clopen pieces around the finitely many participating coordinates,
each coordinate the sole point of maximal rank in its piece.
Include the leftover part as one more piece. Expand the product
using these partitions. A block containing no attaining tuple over
$p$ gives zero there by \eqref{upper}, even if its rank elsewhere
is large. Every remaining block contains just one attaining tuple.
The entire block has rank at most $\rho$ with only possible top
point $p$, so translating and taking the quotient gives precisely
the indicated product in $A$. Additivity finishes the proof.
\end{proof}

\section{Why the graded algebra has no zero divisors}

A product can vanish at a particular point because several tuples
contribute with opposite signs. To rule out loss of an entire
grade we look just below it. At a suitable point only one coordinate
at a time can move. This gives a product rule, but we cannot choose
in advance which factor will have a nonzero contribution.

\subsection{Choosing the point}
Fix $\lambda=\omega^\beta$. Take a finite list of representatives
$H_i$ of classes $x_i\in A_{\alpha_i}$, with each $\alpha_i$
supported on powers at least $\lambda$. Use their smallest carriers
$C_i$. Call an index active if $\alpha_i$ contains $\lambda$,
and suppose at least one active $x_i$ is nonzero. For an active
index delete one copy of $\lambda$ to get $\alpha_i^-$.
For $\eta<\lambda$ put $\xi_i=\alpha_i^-+\eta$.

\begin{lemma}[Common choice of point]\label{common}
For each fixed $\eta<\lambda$ there are infinitely many $s\ne0$
arbitrarily close to zero such that each active carrier containing
$s$ has point rank at most $\xi_i$ there and equality holds
for at least one active index.
\end{lemma}
\begin{proof}
Form the countable compact set
\[
                       E=\bigcup_{i\ {\rm active}} C_i^{(\xi_i)} .
\]
Zero is non-isolated in $E$ because some active $x_i$ is nonzero.
Choose isolated points $s$ of $E$ approaching zero. Each is
isolated in every constituent derived set containing it. In the
other carriers the rank is lower or the point is absent.
\end{proof}

At such an $s$ put $\delta x_i=\sigma_{s,\xi_i}(H_i)$ on active
indices and zero elsewhere. At least one $\delta x_i$ is nonzero.
We use the original carrier for all derivatives of a representative,
so their contributions are $(\partial+s)^j\delta x_i$.

\begin{lemma}[One moving coordinate]\label{cut}
For a monomial of total grade $\tau$ containing $\lambda$, its
symbol at $s$ in grade $\tau^-+\eta$ is
\begin{equation}\label{leib}
                  \sum_i(\delta x_i)\prod_{j\ne i}x_j ,
\end{equation}
where positions are counted with multiplicity. The same rule
holds with the indicated derivative contributions for jet monomials.
If a finite sum of such monomials of grade $\tau$ vanishes in $A$,
then the sum of \eqref{leib} vanishes for all sufficiently high
$\eta<\lambda$ and all corresponding choices in
Lemma~\ref{common} outside a finite exceptional set.
\end{lemma}
\begin{proof}
Consider a tuple summing to $s$. Truncate each point rank by
deleting powers below $\lambda$. Any coordinate away from zero
has rank strictly smaller than its assigned grade. Thus either
a higher coefficient drops at the first difference, or the
coefficient of $\lambda$ drops by at least one. In the first
case take the largest such first difference across coordinates.
There can be no compensating increase there. In the second case
two movements cost at least two copies of $\lambda$. Whenever a higher coefficient drops or there are two movements,
the rank sum falls below $\tau^-$, since a finite natural
sum of tails below $\lambda$ is still below $\lambda$.

To reach the target the only movement must therefore be to $s$
in one active coordinate, with all others at their assigned grades.
Lemma~\ref{common} bounds its rank by $\xi_i$. Lower ranks give
zero. Lemma~\ref{local} now gives \eqref{leib}, also when a
stationary factor has zero class.

For a vanishing sum the sum of the function representatives has
rank strictly below $\tau=\tau^-+\lambda$ or is zero. When
$\lambda>1$, choose $\eta$ so $\tau^-+\eta$ exceeds that residual
rank. When $\lambda=1$, take $\eta=0$ and avoid the finitely many
residual points of rank $\tau^-$. Additivity proves the assertion.
The same choices handle finitely many identities. No derivation
on arbitrary classes at a fixed point has been assumed.
\end{proof}

\subsection{The power that matters}
\begin{theorem}[No zero divisors]\label{domain}
$A$ is an integral domain.
\end{theorem}
\begin{proof}
It suffices to consider homogeneous elements, since the product
of the two highest terms is the only term of its grade. Suppose
$x\ne0$ has least grade $\alpha$ among homogeneous zero divisors.
Taking the highest component of an annihilator gives a nonzero
homogeneous annihilator.
Among all nonzero homogeneous $y$ killed by \emph{some positive
power} of $x$, choose one of least grade $\gamma$. Finally choose
the least $k\ge1$ for this $y$ with $x^k y=0$. We have
\[
                              x^{k-1}y\ne0.
\]
Either grade may be zero, but they cannot both be zero since
$A_0$ is a ring of entire functions without zero divisors.

Use the smallest power occurring in either grade for $\lambda$.
Lemmas~\ref{common} and~\ref{cut} applied to $x^k y$ supply
$\delta x,\delta y$, at least one nonzero, with
\[
                 k(x^{k-1}y)\delta x+x^k\delta y=0.
\]
Multiplying by $x$ gives $x^{k+1}\delta y=0$. If $\delta y\ne0$
it has strictly smaller grade than $\gamma$, contradicting the
choice of $y$. This is why minimizing only over $xy=0$ would
be insufficient. Thus $\delta y=0$ and $\delta x\ne0$. The latter
has grade below $\alpha$ and hence cannot kill $x^{k-1}y$.
Since multiplication by $k$ is injective in a complex vector
space, this is a contradiction. The case of nilpotent $x$ is
included, since $y=1$ would then be available.
\end{proof}

Only now localize at $\Z\setminus\{0\}$, obtaining a graded
domain $G$ with $G_0=F$ and an injection $A\hookrightarrow G$.
The derivation extends by the quotient rule, preserving grades.
In later uses of Lemma~\ref{cut} we clear scalar denominators
and apply the lemma in $A$.

\begin{proof}[Proof of Theorem~\ref{product}]
Choose a real linear functional with unique maxima on both
finite top sets. At the sum of the two maximizers, only this
pair attains the natural sum of the top ranks. The local symbol
is their product, nonzero by Theorem~\ref{domain}. The upper
bound is \eqref{upper}.
\end{proof}

\section{Turning a differential equation into shifted columns}
For a differential field $L$ containing $\C$ in its constants
define its set of exponential rates by
\[
 \Sigma(L)=\{c\in\C:\partial u=cu\ \text{for some }u\in L^\times\}.
\]
It is an additive subgroup. We have $\Sigma(F)=\{0\}$ since a
meromorphic solution is a multiple of $e^{cz}$ and distinct
exponentials are independent over $F$. This is a statement about
$F$, not about $\K$.

\begin{lemma}[Shift test]\label{shift}
If $v_0,\ldots,v_r\in L^\times$ and $s_i-s_j\notin\Sigma(L)$ for
$i\ne j$, then the matrix $((\partial+s_i)^jv_i)_{0\le i,j\le r}$
is invertible.
\end{lemma}
\begin{proof}
Otherwise an operator of order at most $r$ with coefficients
on the left annihilates the $v_i$ under the respective shifts.
Order zero is impossible. Right divide by
$\partial-b$ with $b=s_0+\partial v_0/v_0$ by successively
cancelling leading terms. The scalar remainder is zero on
testing at $v_0$ with shift $s_0$. Shifting respects composition
by the product rule. For $i>0$, $(\partial+s_i-b)v_i$ is nonzero:
otherwise $v_i/v_0$ has logarithmic derivative $s_0-s_i$.
The quotient has lower order and at least as many remaining
solutions as its order plus one, contradicting induction.
\end{proof}

\section{Descent through the ranks}

We work in the differential field $M=\Frac(G)$, available by
Theorem~\ref{domain}. We will use the following elementary fact.
An element $x$ is DA over a differential field $L$ of characteristic
zero exactly when the field $L\langle x\rangle$ generated by its
derivatives has finite ordinary transcendence degree over $L$.
Indeed, at the first dependence take the minimal polynomial of
the highest derivative over the field generated by the preceding
ones. Its derivative in the polynomial variable is nonzero at
that root by separability. Differentiating the equation thus solves
for the next derivative and iteration gives all the rest. The
converse is immediate. This proves transitivity for finite towers
and closure of DA elements under field operations.

\paragraph{Two ways to separate a pair.}
For a countable compact set $C$ define its set of displacements
from accumulation points by
\[
 \Delta(C)=\{u-v:u\in C,\ v\in C^{(1)},\ u\ne v\}.
\]
This set is countable, is unchanged by translation, and can only
shrink on passing to a compact subset. For $\alpha>0$ let
$I(\alpha)$ be the closed ordinal interval from the smallest to
the largest exponent in its Cantor normal form.

Say that two positive ranks with their carriers are \emph{separated}
if either their intervals $I$ are disjoint or their displacement
sets have no common point in some punctured neighbourhood of zero.
Different pairs may use different conditions. The second condition
allows equal ranks.

\begin{theorem}[Relative descent for a family]\label{relative}
Fix a countable ordinal $\theta>0$. Let $L$ be the differential
subfield of $M$ generated over $F$ by all homogeneous elements
whose grades have no terms below $\omega^\theta$.
Let $x_1,\ldots,x_m$ be nonzero classes in $A$ of grades
$0<\alpha_i<\omega^\theta$, represented by $H_i$.
If the pairs $(\alpha_i,C_{H_i})$ are pairwise separated, the
$x_i$ are differentially independent over $L$.
\end{theorem}
\begin{proof}
Fix $L$. Among counterexamples choose one minimizing
$\alpha_1\ns\cdots\ns\alpha_m$. Every proper subfamily is
differentially independent. Each $x_i$ is thus DA over the
differential field generated over $L$ by the others. Indeed,
when we group a relation by its monomials in the jets of $x_i$,
a nonzero coefficient polynomial in the remaining jets cannot vanish.

\paragraph{Choose the relation.}
Clear denominators over $L$. Its generators span a graded subalgebra
over $F$ closed under $\partial$, whose fraction field is $L$.
Split coefficient sums by grade and then collect terms of a
common total grade
\[
              \tau=\gamma\ns\bigoplus_i(d_i\odot\alpha_i),
\]
where $\gamma$ is the coefficient grade and $d_i$ counts jet
factors of $x_i$. Each group vanishes separately in $G$.
At least one group is a nonzero formal polynomial. Among all
such relations of a single grade choose $Q$ of smallest total
jet degree. Scalar denominators may be cleared so all coefficients
belong to $A$. The multidegrees need not agree. The high part
of $\tau$ determines $\gamma$ since every $\alpha_i<\omega^\theta$.

\paragraph{Choose the variable.}
Take $\beta$ least among all exponents in the $\alpha_i$ and
renumber so $\lambda=\omega^\beta$ occurs in $\alpha_1$.
The polynomial must involve $x_1$ by independence of the other
variables. Hence $\lambda$ occurs in $\tau$.
For $Y_{1,j}$ representing $\partial^j x_1$, put
\[
 B_j=Q_{Y_{1,j}}\big((\partial^k x_i)_{i,k}\big),\qquad
 \ell=\max\{j:B_j\ne0\}.
\]
Every nonzero formal partial gives a nonzero value. Otherwise
it would be a relation of smaller total degree and a single grade,
obtained by subtracting the digits of $\alpha_1$ from $\tau$.
In characteristic zero at least one such partial exists.

\paragraph{Isolate a contribution.}
Choose $\eta<\lambda$ as in Lemma~\ref{cut}, and take points $s$
of rank $\xi=\alpha_1^-+\eta$ in $C_{H_1}$ tending to zero.
There are infinitely many, even after the finite exclusions.
When $\alpha_1>1$ take $\xi>0$. Use the same upper carrier for
all derivatives of each $H_i$.

Any other active variable has $\beta$ in its interval, so it
must be separated from the first by displacements. Since zero
is a non-isolated point of every $C_{H_i}$, all sufficiently
small such $s$ are absent from the other active carriers. The
coefficients are inactive. Thus $s$ satisfies the conditions of
Lemma~\ref{common}, with only the first variable contributing.
For $v_s=\sigma_{s,\xi}(H_1)\ne0$, Lemma~\ref{cut} gives
\begin{equation}\label{linear}
                 \sum_{j=0}^{\ell} B_j(\partial+s)^j v_s=0 .
\end{equation}
The coefficients are fixed as $s$ varies. This is a genuine
linear equation with leading coefficient $B_\ell$ in $M$.
Order zero would already be a contradiction.

\paragraph{Replace one member of the family.}
If $\alpha_1>1$, put $E=L\langle x_2,\ldots,x_m\rangle$.
Equation \eqref{linear} makes $v_s$ DA over $E\langle x_1\rangle$.
Since $x_1$ is DA over $E$, transitivity makes $v_s$ DA over $E$.
Clearing denominators yields a nonzero relation on the replacement
family $v_s,x_2,\ldots,x_m$ over $L$.

Its separation persists. The new representative is a translated
clopen contribution, so its displacements are a subset of the
old ones. If another interval was disjoint from $I(\alpha_1)$,
it lay strictly above it by the choice of $\beta$. The largest
exponent of $\xi<\alpha_1$ cannot exceed the old largest exponent,
so the intervals remain disjoint. The new natural sum of grades
is strictly smaller, a contradiction. The next step may choose
a different variable. Keeping the same variable would lose the minimum-exponent condition, for
instance, if lowering $\omega^2+1$ to $\omega^2$ leaves another
variable of rank $\omega$ with the smallest exponent.

\paragraph{Rank one.}
If $\alpha_1=1$, choose $\ell+1$ distinct eligible $s$. Now
$v_s\in F^\times$. Lemma~\ref{shift} gives an invertible matrix
over $F$, still invertible over $M$, whereas \eqref{linear}
puts the nonzero column of $B_j$ in its kernel. This uses no
assertion about $\Sigma(M)$.
\end{proof}

\paragraph{What happens at $\omega\cdot2$?}
With scalar coefficients and $\alpha=\omega\cdot2$, the expected
grade is $\omega\cdot(2d)$. A residual below it is bounded by
$\omega\cdot(2d-1)+m$ for some finite $m$. Choose a point of rank
$\omega+n$ with $n>m$. One movement reaches
$\omega\cdot(2d-1)+n$, while two movements lose a second copy of
$\omega$ that no finite tails can restore. The equation descends
to rank $\omega+n$. We need only one such point. In fact infinitely many are
available for every fixed $n>m$ by Lemma~\ref{common}.

\section{Families and changes of scale}\label{family}

\begin{theorem}[Rank of a family expression]\label{fam}
Let $H_1,\ldots,H_m$ have positive ranks $\alpha_i$ with the
pairs $(\alpha_i,C_{H_i})$ pairwise separated. Then all their jets
are algebraically independent over $\K$. For a nonzero polynomial
in these jets over $R$, the rank of its value is
\[
             \max_{\mathbf d}\ \bigoplus_i(d_i\odot\alpha_i),
\]
where $\mathbf d$ ranges over the occurring multidegrees by function.
\end{theorem}
\begin{proof}
At any choice of top points $a_i$, the translated symbols $x_i$
are differentially independent over $F$ by Theorem~\ref{relative}
with $\omega^\theta>\max_i\alpha_i$. Their representatives are
translated clopen pieces, so the displacement conditions persist.

Write $\tau$ for the displayed maximum. Retain the multidegrees
attaining it and decompose each of their coefficients by rate.
For a fixed retained multidegree $\mathbf d$ and rate $b$, group
the terms as one nonzero polynomial over $\Z$ times $e^{bz}$.
Choose a real linear functional giving unique maxima $a_i$ on
each top set and separating the distinct points
\[
                              b+\sum_i d_i a_i
\]
for these groups. This is possible by avoiding finitely many ties
among all candidate points. At the maximizing point only groups
attaining this maximum can contribute at rank $\tau$, and every
participating factor must be at its maximizing top point.

Several groups may give the very same point. Two such groups
of the same multidegree would have the same $b$ and already be
combined. Therefore their polynomials sum to a nonzero polynomial
by distinct multidegrees. The changes of jet variables given by
$(\partial+a_i)^j$ are invertible and preserve multidegrees.
The local product formula and independence of the $x_i$ give a
nonzero symbol there. The reverse bound follows from \eqref{upper}.
Clear denominators for independence over $\K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $m=1$ in Theorem~\ref{fam}. Separation is vacuous and
the maximum is attained at the largest total degree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{scale}]
For $c\ne0$ the exterior function of $J(cz)$ is
$c^{-1}\ext J(s/c)$, so its smallest carrier is $cC_J$.
All possible exceptional scales for $H(z),J(cz)$ lie in
\begin{equation}\label{ratios}
        \{u/v:u\in\Delta(C_H),\ v\in\Delta(C_J)\}.
\end{equation}
Indeed outside this countable set the displacement sets are
disjoint, and Theorem~\ref{fam} applies.

For the assertion about a single $H$, take the multiplicative
subgroup of $\C^\times$ generated by \eqref{ratios} with $J=H$.
It is countable. A set of representatives of its cosets has
cardinality continuum. Any two distinct representatives have
ratio outside the subgroup, so every finite selection satisfies
Theorem~\ref{fam}.
\end{proof}

\begin{corollary}[An entire orbit]
For all but countably many $q\in\C^\times$, the indexed family
$(H(q^kz))_{k\in\mathbb Z}$ is differentially independent over
$\K$. In particular no nonzero polynomial over $\K$ in finitely
many shifts and their derivatives vanishes on that orbit.
\end{corollary}
\begin{proof}
Exclude all $q$ for which some positive power belongs to
\eqref{ratios} with $J=H$. This discards a countable union of
finite sets. For the others every pair is separated by
displacements, so Theorem~\ref{fam} applies to each finite tuple.
\end{proof}

The candidate list can overestimate the exceptional set. Take
$C=\{0,3\}\cup\{2^{-n}:n\ge0\}$ and $H$ with this smallest
carrier, for instance $e^{3z}+\sum_{n\ge0}2^{-n}e^{2^{-n}z}$.
Then $\Delta(C)\cap3\Delta(C)=\{3\}$. Although $3$ is on the
list, $H(z)$ and $H(3z)$ are differentially independent since
the overlap stays away from zero.

\paragraph{Sharpness and a complete relation ideal.}
Fix real $0<r,t<1$ and set
\[
 H(z)=\sum_{n\ge0}t^n e^{r^n z},\qquad
                 H(z)-tH(rz)=e^z .
\]
In coefficient form this is simply
\[
                         H(z)=\sum_{k\ge0}\frac{1}{1-tr^k}\frac{z^k}{k!}.
\]
The series converges normally on compact sets. Its exterior
function $\sum_{n\ge0}t^n/(s-r^n)$ has a pole at each $r^n$
and no singularities outside their closure. Thus $\Delta(C_H)$
is exactly $\{r^n:n\ge0\}$, since zero is the only accumulation
point. The exceptional ratios for two copies are \emph{exactly}
$r^{\mathbb Z}$ by \eqref{ratios} and the displayed equation.

More generally let $Y_c$ stand for $H(cz)$, $c\in\C^\times$.
Over $\K$ the full differential ideal of relations is generated by
\[
                         Y_c-tY_{rc}-e^{cz}.
\]
Indeed choose one representative per coset of $r^{\mathbb Z}$.
The equations and their derivatives eliminate every other jet by
finite forward or backward substitution, since $t$ is invertible.
The remaining jets are algebraically independent by
Theorem~\ref{fam}. Thus a relation reduces to the zero polynomial.
In particular the differential transcendence degree for any finite
selection equals the number of represented cosets.

\section{What the rank detects}

Theorem~\ref{fam} shows that ranks $1,\omega,\omega^2,\ldots$ suffice even for
an infinite sequence since every relation uses finitely many
functions. Distinct ranks alone fail. Take $H$ of rank one and
$J=H^2$. Their ranks are one and two, yet $J-H^2=0$. In fact
no nontrivial linear differential relation over $\K$ exists
between them, even allowing a constant term. By the scalar theorem
a nonzero linear operator on $J$ gives rank two after clearing
denominators, whereas the remaining terms have rank at most one.
One can even keep both ranks and both top sets fixed while
changing the answer. Take $U$ of rank $\omega$ and $V$ of rank
one. Compare
\[
                  (U,U^2),\qquad (U,U^2+V).
\]
The first pair has no affine linear differential relation by
the same rank argument. The second is differentially independent
by Theorem~\ref{fam} and the invertible substitution
$(X,Y)\mapsto(X,Y+X^2)$. Adding $V$ changes no symbol of rank
$\omega\cdot2$. Thus even all the top symbols together with all
linear differential relations fail to determine the nonlinear
relations.

\paragraph{Which points survive?}
There is also an exact answer at the top rank, including interior
collisions. Write $T(H)$ for the finite last set of $C_H$ and form
the finite formal sum
\[
 S(H)=\sum_{a\in T(H)}x_a [a],\qquad
 [a][b]=[a+b],\qquad \nabla(x[a])=((\partial+a)x)[a],
\]
where $x_a$ is the translated symbol. For a coefficient in $R$
use its finite exponential decomposition, sending zero to zero.
Lemma~\ref{local} and Theorems~\ref{main} and~\ref{product} give
\[
 S(HJ)=S(H)S(J),\qquad
 S(P(H,\ldots,D^rH))=P_d(S(H),\ldots,\nabla^r S(H)),
\]
where $P_d$ retains the terms of highest total degree and replaces
their coefficients by their formal sums. The second identity
assumes $h(H)>0$. In particular, if $A$ is the union of the last
sets of the nonzero degree-$d$ coefficients, then
\[
 \operatorname{conv} T(P(H,\ldots,D^rH))
 =\operatorname{conv} A+d\,\operatorname{conv} T(H).
\]
Indeed each vertex of the right side is exposed by a generic
functional, so the nonvanishing argument applies there. The reverse
inclusion follows from the formal sum. For a family as in Theorem~\ref{fam} the same reasoning gives
\[
 \operatorname{conv}T(P)=
 \operatorname{conv}\!\bigcup_{\mathbf d\ {\rm maximizing}}
 \left(A_{\mathbf d}+\sum_i d_i\,\operatorname{conv}T(H_i)\right).
\]
Here $T(P)$ refers to the evaluated expression and $A_{\mathbf d}$
is the set of its input coefficient rates at multidegree $\mathbf d$.
The sum inside the parentheses is a Minkowski sum. At a vertex,
the tie argument in Theorem~\ref{fam} handles all maximizing
multidegrees simultaneously.

Interior losses really occur.
For $U$ with sole top point zero and positive rank, take
$H=(1+e^z)U$ and $J=(1-e^z)U$. The two contributions at one
cancel, leaving exactly zero and two as top points of $HJ$.

\paragraph{A valuation.}
Identify ranks with their finitely supported coefficient vectors,
ordered at the greatest differing exponent. Allow signed integer
coefficients. On the fraction field of the ring of countably
carried transforms the rule
\[
                  \nu(H/J)=h(J)-h(H)
\]
for nonzero fractions is well defined by Theorem~\ref{product}.
It is additive on products and satisfies the valuation inequality
on sums by the finite union bound, with $\nu(0)=+\infty$.
Moreover $\nu(Du)\ge\nu(u)$ by the quotient rule.

\begin{corollary}[What remains at rank zero]
A nonzero countably carried transform is DA over $\C(z)$ precisely
when its carrier is finite and in its unique decomposition
$H=\sum_a e^{az}U_a$ every $U_a\in\Z$ is DA over $\C(z)$.
\end{corollary}
\begin{proof}
Finiteness follows from Theorem~\ref{main}. The subgroup generated
by the finitely many rates is free abelian of finite rank. Take
a basis and choose integer weights on it inducing distinct weights
$w(a)$ on the given rates, by avoiding finitely many hyperplanes.
The basis exponentials are algebraically independent over $F$ by
linear independence of distinct rates. Scaling them by $2$ raised
to their respective weights therefore defines a differential
automorphism of their rational function field over $F$. Applying
successive powers to $H$ gives DA elements if $H$ is DA, since
$\C(z)$ is fixed. Vandermonde inversion at the distinct numbers
$2^{w(a)}$ recovers each summand. Divide by the DA exponentials.
The converse follows by closure.
\end{proof}

\section{Examples at every countable rank}\label{examples}

\paragraph{Iterated tangents.}
Inductively $f_m(0)=0$ and $f_m'(0)=1$, so each germ is
nonconstant. The identity
$f_{m+1}'=(1+f_{m+1}^2)f_m'$ gives differential algebraicity
by transitivity. Start on the sphere with $S_0=\{\infty\}$,
the pole of $f_0$. Given $S_m$, adjoin all points off $S_m$
where $f_m$ takes a value in $\pi/2+\pi\mathbb Z$ to form $S_{m+1}$.
These new points are isolated poles of $f_{m+1}$. They are locally
finite off $S_m$ by local boundedness and the identity theorem,
so $S_{m+1}$ is compact and countable.

Inductively every isolated point of $S_m$ is a pole of $f_m$.
Near such a pole the function takes all sufficiently large values,
so the new poles accumulate there. Density of isolated points
gives $S_{m+1}^{(1)}=S_m$, and all points of $S_{m+1}$ are
genuine singularities. Hence its last stage is $m+1$.
Inversion preserves that positive rank.

\paragraph{Prescribing a countable ordinal.}
Set $C_0=\{0\}$. For a positive countable ordinal $\alpha$ take
a nondecreasing sequence $\alpha_n<\alpha$ with
$\sup_n(\alpha_n+1)=\alpha$, constant at the predecessor for a
successor. Define
\[
 C_\alpha=\{0\}\cup\bigcup_{n\ge1}
             (2^{-n}+2^{-n-2} C_{\alpha_n}).
\]
Inductively these are countable compact subsets of $[0,1]$.
The copies are disjoint and relatively open and closed, with
only zero as a possible limit across copies. At every stage
$\rho<\alpha$ infinitely many copies survive, forcing zero to
survive the next stage. At $\alpha$ only zero remains.
For $\omega\cdot2$ use $\alpha_n=\omega+n$.

Enumerate the isolated points of $C_\alpha$ for $\alpha>0$ as
$p_j$, $j\ge1$. The pair
\[
 f(q)=\sum_{j\ge1}\frac{2^{-j}}{1-p_jq},
 \qquad H(z)=\sum_{j\ge1}2^{-j}e^{p_jz}
\]
satisfies $H=\B f$ by absolute convergence near zero. The exterior
series continues as $\sum_j 2^{-j}/(s-p_j)$ by local uniform
convergence off $C_\alpha$. Every isolated point has nonzero
residue, so density forces the full carrier. These examples
realize every positive countable rank. No DA hypothesis on $f$
is needed or implied.

\paragraph{Scope and verification.}
The proof uses compact countable carriers throughout. A countable
list of poles with an uncountable closure does not qualify.
The descent removes the ordinal bound in \cite{relations}.
It leaves open the classification of joint relations for overlapping
ranks and the general question of simultaneous differential
algebraicity. AI assistance was used in proof development, writing
and finite checks. The accompanying Lean~4 files
(\texttt{CarrierRank.lean}, \texttt{CarrierCut.lean}, and
\texttt{CarrierDigits.lean}, publicly archived at
\url{https://github.com/jounih/countable-singularities-lean})
check the common-point lemma
for closed countable levels, the digit comparison for two or more
movements, and the power-annihilator argument given the cut rule.
The derivation of that rule from analytic localization, the
identification of ranks with their digits, and the differential
descent remain paper proofs.


\begin{thebibliography}{9}
\bibitem{borel2026} J. Helminen, \emph{Differential Transcendence After
Factorial Division: Partitions, Meromorphic Functions and Quasimodular
Forms}, HexagonMath \href{https://hexagonmath.org/abs/2612.04385}{hexagon:2612.04385},
2026.
\bibitem{relations} J. Helminen, \emph{Relations after factorial
division}, manuscript, 2026.
\bibitem{LM} S. L'Innocente and V. Mantova, \emph{A factorisation
theory for generalised power series and omnific integers},
\href{https://arxiv.org/abs/1710.07304}{arXiv:1710.07304}.
\bibitem{pak} I. Pak, \emph{Complexity problems in enumerative
combinatorics}, Proc. ICM Rio de Janeiro, 2018,
\href{https://arxiv.org/abs/1803.06636}{arXiv:1803.06636}.
\end{thebibliography}
\end{document}